\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}

\usepackage{lmodern,mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{183B56}
\definecolor{verm}{HTML}{B43B26}
\definecolor{sea}{HTML}{006779}
\definecolor{muted}{HTML}{677784}
\definecolor{wash}{HTML}{EAF0F2}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Leandre Rutz},
 pdftitle={Hamilton decompositions of Cartesian products with the infinite square grid},
 pdfsubject={Hamilton double rays in Cartesian products with finite and infinite factors},
 pdfkeywords={graph decomposition, Cartesian product, Hamilton double ray, infinite square grid}]{hyperref}
\newcommand{\cp}{\mathbin{\square}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\cont}{2^{\aleph_0}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title[Hamilton decompositions over the square grid]{Hamilton decompositions of Cartesian products\\ with the infinite square grid}
\author{Leandre Rutz}
\date{1 January 2027}
\begin{document}
\begin{abstract}
Let \(F\) be a nonempty finite simple graph whose edges partition into \(s\ge1\) Hamilton
cycles. We prove that the Cartesian product of \(F\) with the infinite
square grid decomposes into \(s+2\) spanning double rays. In particular,
three such rays suffice when \(F\) is an odd cycle, answering a question
of Neubecker. More generally, if \(G\) and \(H\) decompose into \(p\)
and \(q\) spanning double rays, respectively, with \(p,q\ge1\), then \(F\cp G\cp H\) has
\(\cont\) pairwise nonisomorphic decompositions into \(s+p+q\)
spanning double rays. We give a criterion for joining the components of
a spanning \(2\)-factor across copies of a double ray. A preliminary
switch places two edges of a distinguished colour on different double
rays, allowing a later merger to preserve the absence of finite cycles
in that colour. The proof is formalised in Lean~4.
\end{abstract}
\maketitle
\markboth{Leandre Rutz}{Hamilton decompositions over the square grid}

\section{Introduction}\label{sec:intro}

Let \(P\) be the graph on \(\Z\) in which consecutive integers are adjacent,
and let \(L=P\cp P\) be the infinite square grid. Neubecker \cite{N22}
asked whether the edges of \(C_m\cp L\) can be partitioned into three
spanning copies of \(P\) when \(m\) is odd. The analogous construction with only one
infinite direction runs into a parity obstruction. In \(C_m\cp P\) the
cut between successive layers has \(m\) edges. Each spanning double ray must cross it an odd number of
times, since the cut is finite and both sides are infinite. A decomposition
into two such rays would therefore force \(m\) to be even.

All graphs are nonempty, simple, undirected and locally finite. A \emph{double ray}
is a copy of \(P\). A Hamilton decomposition is a partition of the edge
set into Hamilton cycles for a finite graph and into spanning double rays
for an infinite graph. We consider decompositions with a positive finite
number of parts. In the Cartesian product \(G\cp H\), an edge changes
one coordinate along an edge of its factor and fixes the other coordinate.

We call two decompositions \emph{isomorphic} if a graph automorphism
takes the parts of one to the parts of the other, in any order.

\begin{theorem}\label{th:grid}
If a finite graph \(F\) decomposes into \(s\) Hamilton cycles, then
\(F\cp L\) has \(\cont\) pairwise nonisomorphic decompositions into \(s+2\) spanning double rays.
In particular, \(C_m\cp L\) has \(\cont\) such decompositions into three parts
for every \(m\ge3\).
\end{theorem}

The grid is the simplest instance of a more general product theorem.

\begin{theorem}\label{th:main}
Let \(F\) be finite with a decomposition into \(s\) Hamilton cycles.
Let \(G,H\) be infinite with decompositions into \(p,q\) spanning
double rays, respectively.
Then \(F\cp G\cp H\) has \(\cont\) pairwise nonisomorphic Hamilton
decompositions, each with \(s+p+q\) parts.
\end{theorem}

The number of parts is forced by the degree. For \(G=H=P\) this gives
Theorem~\ref{th:grid} and, in particular, \(\cont\) nonisomorphic
decompositions even for \(C_3\cp L\).

\subsection{Related work}
Bermond \cite[Conjecture~1.11]{Bermond} asked whether the Cartesian
product of two Hamilton-decomposable finite graphs always admits a
Hamilton decomposition. Stong \cite[Theorem~14]{Stong} gave sufficient
conditions on the orders and degrees. The finite simple case is treated
in \cite[Theorem~1.1]{Rutz}.

Erde, Lehner and Pitz \cite[Theorem~1.2]{ELP} proved the product
theorem for two infinite graphs. In the mixed case discussed by
Neubecker \cite[\S1.4.1]{N20}, the cut above precludes an unrestricted
theorem. Theorem~\ref{th:main} applies when the infinite factor splits
as a product of two infinite graphs with Hamilton decompositions.

\subsection{Outline}
We first colour \(F\cp G\) so that each colour consists of double rays.
One distinguished colour \(R\), called red, is already a single spanning double ray.
For each other colour, alternating squares with \(R\) connect its components
in an auxiliary graph. Section~\ref{sec:finite} constructs the colouring
using the ordered selection lemma of \cite{Rutz}, proved again in Appendix~\ref{sec:appendix}.

We adapt the covering method of Erde, Lehner and Pitz
\cite[\S\S3--4]{ELP}. A switch that joins two cycles of the target
colour could cut a finite cycle out of the red double ray. We first
separate the two red edges involved, using an extra level of \(H\).
Only then do we close the rows into finite cycles, merge them and open
the resulting cycle into a double ray. Section~\ref{sec:cover} proves
the covering lemma. Section~\ref{sec:limit} uses distances along the
rays to distinguish the decompositions.

\subsection{Formal verification and author contribution}
The accompanying \href{https://github.com/leandrerutz/math-preprints/tree/main/infinite-grid}{Lean~4 formalisation}
proves both theorems, including the count up to isomorphism.
Appendix~\ref{sec:lean} records the correspondence between the
proof and the formal statements. The author directed the research,
helped develop the proof and checked the arguments.

\section{A criterion for the first factor}\label{sec:criterion}

Let \(K\) be an infinite graph whose edges are partitioned into a finite
set \(\mathcal T\) of spanning \(2\)-factors. Suppose every component of
every factor is a double ray, and fix \(R\in\mathcal T\) which is a
single double ray. We identify a factor with its colour and call \(R\) red.
A \emph{square} is a cycle of length four, possibly with chords.

For \(T\in\mathcal T\setminus\{R\}\), let \(J_T\) be the graph on the
components of \(T\) in which distinct \(D,D'\) are adjacent if there are
infinitely many distinct squares alternating between \(T\) and \(R\)
with one \(T\)-edge in \(D\) and one in \(D'\). Equivalently, such a
square can be found disjoint from any prescribed finite vertex set,
since a vertex lies in only finitely many squares. Set \(J_R\) to be
the graph on a single vertex.

Equivalently, one can work on \(V(K)\), allowing steps along \(T\)
and steps between vertices whose components admit such squares.
For the latter condition it suffices to be able to place one specified
corner outside any finite set. Indeed, enlarging the set by its
distance-two neighbourhood excludes all four corners. Contracting the
\(T\)-components recovers \(J_T\) after loops are discarded.

\begin{proposition}\label{prop:criterion}
Suppose \(K,\mathcal T,R\) are as above and every \(J_T\) is connected.
If \(H\) decomposes into \(q\) spanning double rays, then \(K\cp H\)
has \(\cont\) pairwise nonisomorphic Hamilton decompositions into
\(|\mathcal T|+q\) parts.
\end{proposition}

We allow \(T\) to have infinitely many components. If all the factors
are connected, the hypothesis on \(J_T\) is automatic. This gives
the same multiplicity for the product of two infinite graphs with
Hamilton decompositions.

\section{The colouring of the first two factors}\label{sec:finite}

Let \(C_0,\ldots,C_k\) be the supplied Hamilton cycles of \(F\),
where \(k=s-1\). Put \(n=|V(F)|\) and \(b=n-s\). Simplicity gives
\(n\ge 2s+1\), whence \(b\ge2\). Write \(C_0\) in the order
\[
        (u,x_1,\ldots,x_k,t_b,t_{b-1},\ldots,t_1).
\]

\begin{lemma}[Ordered selection {\cite[Lemma~2.2]{Rutz}}]\label{lem:select}
One can orient and select one edge of each of \(C_1,\ldots,C_k\)
so that the tails exhaust \(x_1,\ldots,x_k\), the heads are distinct,
and the head at \(x_j\) belongs to
\[
        \{x_{j+1},\ldots,x_k\}\ \cup\ \{t_2,\ldots,t_b\}.
\]
\end{lemma}

See Appendix~\ref{sec:appendix} for a proof. For \(k=0\) the selection is empty. Add \(u\to t_1\) from \(C_0\). Denote the selected
arc of \(C_i\) by \(a_i\to b_i\), and put \(P_i=C_i-a_i b_i\).
The selected arcs form a spanning directed linear forest \(D\), including
isolated vertices. Indeed, both directed degrees are at most one, and
an arc between two \(x_j\)'s increases the index. The vertex \(u\) has
no incoming arc. The paths of \(D\) have precisely \(t_1,\ldots,t_b\)
as their terminal vertices.
Here \(t_b,\ldots,t_1\) occur in this order on the path from \(u\)
to \(t_1\). A singleton is both a source and a terminal.

\begin{lemma}\label{lem:colouring}
If \(G\) decomposes into \(p\) spanning double rays, then \(K=F\cp G\)
satisfies the hypotheses of Proposition~\ref{prop:criterion} with
\(|\mathcal T|=s+p\).
\end{lemma}

\begin{proof}
Write \(X_1,\ldots,X_p\) for the double rays of \(G\) and index
\(V(G)\) by \(\Z\) in the order of \(X_1\). In layer \(z\) give the
copy of \(P_i\) colour \(A_i\). Between \(z\) and \(z+1\) give \(A_i\)
the edge in the column
\[
      \begin{cases}
         b_i,&z\text{ even},\\
         a_i,&z\text{ odd}.
      \end{cases}
\]
The heads are distinct and the tails are distinct, so these edges do
not conflict. In order of increasing \(z\), colour \(A_i\) traverses
\(P_i\) from \(a_i\) to \(b_i\) in each even layer and in reverse in
each odd layer. It is a spanning double ray. Take \(R=A_0\).

Give the remaining edges of \(F\cp X_1\) colour \(B\). These are the
copies of \(D\), with orientations forgotten, and the edges between \(z\) and \(z+1\)
at sources of \(D\) for even \(z\) and at terminals for odd \(z\).
Thus each path of \(D\) gives one component of \(B\), a double ray
traversing the path from terminal to source at even \(z\) and in
reverse at odd \(z\). This includes the case of a singleton.
For \(1\le j<b\) and every odd \(z\), the two \(B\)-edges at
\(t_j,t_{j+1}\) between layers \(z,z+1\) form a square with the
two copies of the \(R\)-edge \(t_jt_{j+1}\).
Consequently \(J_B\) contains a spanning path in terminal order.

For \(2\le i\le p\) give all copies of \(X_i\) a separate colour \(T_i\),
one colour per index. Its components are the copies indexed by \(v\in V(F)\).
For each \(vw\in E(P_0)\) and each \(zz'\in E(X_i)\), the four vertices
in \(\{v,w\}\times\{z,z'\}\) give an alternating \(T_i,R\)-square.
It follows that \(J_{T_i}\) contains a copy of the spanning path \(P_0\).
This accounts for all edges in \(s+1+(p-1)=s+p\) colours.
\end{proof}

\begin{example}[The triangle]\label{ex:triangle}
For \(C_0=(u,t_2,t_1)\) take \(G=P\). The path of \(R\) inside
each layer is \(u,t_2,t_1\) or its reverse. The forest \(D\) consists
of \(u\to t_1\) and the singleton \(t_2\). Thus \(B\) has two components.
The alternating square between layers \(1\) and \(2\) in
Figure~\ref{fig:triangle} recurs at every odd layer. This verifies
the criterion directly. For any \(C_m\) only the edge \(u\to t_1\)
needs to be selected.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.88cm,y=.73cm,font=\small,line cap=round,
 r/.style={draw=verm,line width=1.15pt},
 b/.style={draw=sea,line width=1.18pt,dash pattern=on 3.4pt off 2pt}]
\fill[wash,rounded corners=3pt] (1.87,-.24) rectangle (3.13,1.26);
\foreach \z in {0,...,5}{
  \draw[r] (\z,0)--(\z,2);
  \node[below=4pt] at (\z,0){\(\the\numexpr\z-1\relax\)};
}
\foreach \z in {0,2,4}{
  \draw[r] (\z,2)--++(1,0);
  \draw[b] (\z,0)--++(1,0);
}
\foreach \z in {1,3}{
  \draw[r] (\z,0)--++(1,0);
  \draw[b] (\z,2)--++(1,0);
}
\draw[r] (-.52,0)--(0,0) (5,0)--(5.52,0);
\draw[b] (-.52,2)--(0,2) (5,2)--(5.52,2);
\draw[b] (-.52,1)--(5.52,1);
\foreach \z in {0,...,5}{
  \draw[b,preaction={draw=white,solid,line width=3.6pt}] (\z,0)
    .. controls +(-.31,.45) and +(-.31,-.45) .. (\z,2);}

\foreach \z in {0,...,5}{\foreach \v in {0,1,2}{\fill[black] (\z,\v) circle (1.5pt);}}
\foreach \v/\lab in {0/t_1,1/t_2,2/u}{\node[left] at (-.58,\v){\(\lab\)};}
\node[left] at (-.58,-.52){\(z\)};
\end{tikzpicture}
\caption{The two colours on \(C_3\cp P\). Solid edges form \(R\).
Dashed edges form the two components of \(B\). The shaded square has
one dashed edge in each component.}
\label{fig:triangle}
\end{figure}

\begin{proof}[Proof of Theorems~\ref{th:grid} and \ref{th:main}]
Apply Proposition~\ref{prop:criterion} to the colouring of
Lemma~\ref{lem:colouring} with \(K=F\cp G\). Taking \(p=q=1\)
gives the square grid.
\end{proof}

\section{Covering a finite set}\label{sec:cover}

We now work under the hypotheses of Proposition~\ref{prop:criterion}.
Fix a Hamilton decomposition \(Y_1,\ldots,Y_q\) of \(H\).
In the \emph{standard colouring} \(c_0\) of \(K\cp H\), every copy
of \(K\) carries the colours in \(\mathcal T\), and every copy of \(H\)
carries \(q\) further colours, one for each \(Y_i\). Call the former
colours horizontal and the latter vertical. Write \(V=Y_1\).
All monochromatic components are double rays.

Call a colouring \emph{admissible} if it uses this palette, differs
from \(c_0\) on finitely many edges, and each colour is a spanning
\(2\)-factor with no finite cycle. For a colouring \(c\), let
\(S(c)\) consist of the endpoints of edges on which \(c\) differs from
\(c_0\). A switch exchanges two colours on an alternating square.
It preserves the degree in every colour.

\begin{lemma}[Covering lemma]\label{lem:cover}
Let \(c\) be admissible, \(W\) a finite vertex set and \(T\) any
target colour. Finitely many switches, each disjoint from \(W\), produce
an admissible colouring in which a single \(T\)-component contains \(W\).
\end{lemma}

\noindent\textit{Proof of Lemma~\ref{lem:cover}.}
Intermediate colourings may have finite cycles of colour \(T\).
We record how a switch affects one of its colours. A set is
\emph{closed} in that colour if no edge of the colour leaves it.
A finite set in a \(2\)-factor has an even number of edges leaving it,
by summing the degrees over the set.

Suppose that the two edges removed from the colour lie in different
components. Let \(C\) be any old component and \(D\) any new one.
At most one old edge leaves \(C\cap D\), since such an edge must have
been removed and at most one was removed in \(C\). If \(C\cap D\)
is finite, it is therefore closed in the old colour. Thus
\[
  C\cap D\ne\varnothing,\quad
  C\ \text{or}\ D\ \text{finite}
  \quad\Longrightarrow\quad C\subseteq D.
\]
In particular, two double rays yield no finite component. Every old
cycle stays together. Since each new edge links the two old components,
two cycles merge into one, and switching a cycle with a double
ray places the entire cycle on a double ray.

\subsection{Grids and places for switches}\label{sec:places}
Coordinates always refer to \(c_0\). For a horizontal target \(T\), take one grid \(D\cp Y_1\) for
each component \(D\) of \(T\) in \(K\). The rows run along copies of
\(D\), the columns along copies of \(Y_1\). For a vertical target
\(T=Y_i\), take the single grid \(R\cp Y_i\) with rows along \(Y_i\)
and columns along \(R\). In either case the rows have colour \(T\)
and the columns have one auxiliary colour, denoted by \(A\). Thus
\(A=V\) for horizontal targets and \(A=R\) for vertical targets.
The grids partition the vertex set, and distinct columns are
distinct standard double rays of colour \(A\).

Write \((z,y)\in\Z^2\) for the coordinates within a grid in the row
and column directions, respectively. For horizontal targets use the
same indexing of \(Y_1\) in all grids. Put \(S=W\cup S(c)\).
For a horizontal target choose a nonempty finite subtree \(\mathcal D\)
of \(J_T\) containing all vertices whose grids meet \(S\). This is
possible by connectedness and finiteness of \(S\). Select the grids
of this tree. For a vertical target select the unique grid.

\subsection{Separating the red edges}\label{sec:bridge}
This step is needed only for a tree with at least one edge. Then \(T\)
is horizontal and \(T\ne R\). For each tree edge \(e=DD'\) we
reserve an alternating square for a possible merger and immediately
perform a preliminary switch. These preliminary switches leave \(T\)
unchanged.

Work through the tree edges in any order. For \(e\), project \(S\) and
the vertices of all previous preliminary switches onto \(K\). In the
order of \(R\), enclose the projection in a finite interval and extend
the interval by two vertices at each end. Choose a witnessing square
\(Q_e\) in \(K\) avoiding this interval. Write \(f_e,g_e\) for its
opposite red edges. The other two edges belong to \(D,D'\).
Since \(f_e,g_e\) are disjoint, there is an edge \(\ell_e\) strictly
between them in the edge order of \(R\). Take the first such edge
starting from \(f_e\) towards \(g_e\). Both endpoints of \(\ell_e\)
avoid the original projection.

Choose two consecutive heights \(y_e,y_e+1\) above all heights in
\(S\) and all previously chosen heights. Reserve the copy of \(Q_e\)
at height \(y_e\). Switch the \(R,V\)-square on the two copies of
\(\ell_e\) at these heights. The red rows were intact by the choice
of heights, and the two vertical lines were intact by the choice of
projection. The switch therefore creates no finite component in
either colour.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.86cm,y=.91cm,font=\small,line cap=round,
 rededge/.style={draw=verm,line width=1.08pt},
 vedge/.style={draw=ink,line width=1pt,dash pattern=on 2pt off 1.9pt}]
\foreach \d/\lab in {0/{Before separation},8.4/{After separation}}{
\begin{scope}[shift={(\d,0)}]
 \node at (3,1.93) {\lab};
 \foreach \y in {0,1}{
   \draw[rededge] (0,\y)--(2.5,\y) (3.5,\y)--(6,\y);
   \foreach \x in {2.5,3.5}{\fill[ink] (\x,\y) circle (1.35pt);}
 }
 \foreach \x/\lab in {1.93/f_e,4.85/g_e}{
    \draw[verm,line width=2.15pt] (\x-.57,0)--(\x+.57,0);
    \foreach \a in {-.57,.57}{\fill[ink] (\x+\a,0) circle (1.35pt);}
    \node[below=1.7pt] at (\x,0) {\(\lab\)};}
\end{scope}}
\foreach \x in {2.5,3.5}{\draw[vedge] (\x,0)--(\x,1);}
\foreach \y in {0,1}{\draw[rededge] (2.5,\y)--(3.5,\y);}
\node[below=1.7pt] at (3,0) {\(\ell_e\)};
\foreach \x in {10.9,11.9}{\draw[rededge] (\x,0)--(\x,1);}
\foreach \y in {0,1}{\draw[vedge] (10.9,\y)--(11.9,\y);}
\draw[-{Stealth[length=2.4mm]},ink,semithick] (6.6,.5)--(7.8,.5);
\node[left] at (0,0){\(y_e\)};\node[left] at (0,1){\(y_e+1\)};
\end{tikzpicture}
\caption{Two copies of the distinguished double ray in their linear
order. Solid edges have colour \(R\), dashed edges colour \(V\).
After switching at \(\ell_e\), the highlighted edges belong to different
red double rays. The horizontal distances are schematic.}
\label{fig:separate}
\end{figure}

In the two red rows, the two half-lines on the \(f_e\) side of the
cut are now joined to one another and form a closed set in red. The
other two half-lines form a second red double ray
(Figure~\ref{fig:separate}). Thus the reserved red edges lie on
different double rays. Even when \(\ell_e\) shares an endpoint with
\(f_e\) or \(g_e\), no edge of the reserved square was switched.
Later preliminary switches use disjoint pairs of heights. The two
red double rays therefore stay separate until we consider \(Q_e\).

\subsection{Closing the rows}\label{sec:rows}
Let \(c_1\) be the colouring after all preliminary switches. Choose
integers \(M\ge0\), \(h\ge1\) so large that every vertex of
\(S\cup S(c_1)\) and of the reserved squares satisfies
\begin{equation}\label{eq:box}
       |z|\le M,\qquad -2h<y<2h-1
\end{equation}
in its own grid. Vertices of preliminary switches may lie in unselected
grids. All vertices of \(S\) and of the reserved squares lie in selected
grids. In each selected grid use the \(4h\) rows from \(-2h\) to \(2h-1\).
Both boundary rows are unchanged.

The following coordinates make the disjointness of all column pairs
explicit. For a row \(y\) put
\[
 \rho(y)=M+20h+2+4\lfloor y/2\rfloor,\qquad
 \sigma(y)=M+6h+1+2y .
\]
For each even \(y\) in the range, pair row \(y\) with row \(y+1\).
On each side \(\varepsilon\in\{-1,1\}\) switch the \(T,A\)-square
on these rows in columns \(\varepsilon\rho(y)\) and
\(\varepsilon(\rho(y)+1)\). Call this a \emph{cut}. It replaces the
two horizontal target edges by two vertical ones, one joining the
inner endpoints and one joining the outer endpoints.

On each side the columns with \(M+2h+1\le |z|\le M+10h\) form a
strip. For each row \(y\) we set aside the pair of columns
\(\varepsilon\sigma(y),\varepsilon(\sigma(y)+1)\) in this strip.
These pairs are disjoint. The cut pairs are also disjoint and lie
farther out, since \(\rho(y)\ge M+16h+2\). Thus every switch using
columns in this construction takes its auxiliary edges from two
distinct untouched \(A\)-lines. The switches at the reserved \(Q_e\)
use only \(T,R\) with \(A=V\), so they do not affect these lines.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.365cm,y=.58cm,font=\small,line cap=round,
 target/.style={draw=sea,line width=1.16pt},
 site/.style={draw=muted,line width=.66pt,dash pattern=on 2pt off 1.6pt}]
\fill[wash] (-3.5,.65) rectangle (3.5,2.35);
\foreach \s in {-1,1}{
 \begin{scope}[xscale=\s]
 \draw[muted,thin] (3.7,-.58)--(11.3,-.58);
 \foreach \x in {3.7,11.3}{\draw[muted,thin] (\x,-.44)--(\x,-.72);}
 \foreach \y/\z in {0/13,2/15}{
   \draw[target] (3.5,\y)--(\z,\y)--(\z,\y+1)--(3.5,\y+1);
   \draw[target] (17,\y)--(\z+1,\y)--(\z+1,\y+1)--(17,\y+1);
   \foreach \t in {0,1}{\foreach \d in {0,1}{\fill[ink] (\z+\d,\y+\t) circle (1.45pt);}}
 }
 \foreach \x/\y in {4/0,6/1,8/2}{
    \foreach \d in {0,1}{\draw[site] (\x+\d,\y)--(\x+\d,\y+1);
      \foreach \t in {0,1}{\fill[ink] (\x+\d,\y+\t) circle (1.22pt);}}
 }
 \end{scope}
 \node at (7.5*\s,-1.13) {strip};
}
\draw[target] (-3.5,3)--(3.5,3) (-3.5,0)--(3.5,0);
\draw[target] (-17,4)--(17,4);
\foreach \x in {10,11}{\draw[verm,densely dashed,thick] (\x,3)--(\x,4);
 \foreach \y in {3,4}{\fill[ink] (\x,\y) circle (1.45pt);}}
\node[above,verm] at (10.5,4.15) {reopen};
\foreach \y in {1,2}{
  \draw[target] (-3.5,\y)--(-2.5,\y) (2.5,\y)--(3.5,\y);
  \draw[sea,thick,dotted] (-2.5,\y)--(-1.6,\y) (1.6,\y)--(2.5,\y);}
\node[ink] at (0,1.5){\(S\)};
\node[above] at (-14.4,4.15) {outside row};
\end{tikzpicture}
\caption{A selected grid with \(h=1\), drawn with compressed spacing. Solid lines
show target edges after the cuts. The shaded region may contain old
changes and reserved squares. Dashed segments mark the available squares for joining rows
and for the final switch. Each square uses its own pair of columns.}
\label{fig:caps}
\end{figure}

Let \(U\) consist of all vertices in the selected grids with
\(-2h\le y\le 2h-1\) and \(|z|\le\rho(y)\). This finite set contains
\(W\). All earlier target changes have both ends in \(U\), since the
preliminary switches left \(T\) unchanged. No target edge leaves \(U\)
after the cuts, as \(\rho(y)=\rho(y+1)\) for even \(y\).
Outside \(U\) the paired half-lines are joined in twos and all remaining
target lines are intact. Inside \(U\) every target component is a
cycle. Every such cycle uses an inner joining edge, for otherwise it
was already present in \(c_1\). Following the row inwards from this
edge shows that the cycle meets a strip (Figure~\ref{fig:caps}).

\subsection{Merging the cycles}
We now consider the reserved squares \(Q_e\) at heights \(y_e\),
together with the following squares in each selected grid. For each
\(-2h\le y<2h-1\) take the square on rows \(y,y+1\) in the pair of
columns set aside for \(y\) in each strip. The pair for the top row
is left free.

Visit this finite collection in any order. Each square is still
alternating when visited. Indeed, the strip squares use separate
columns outside the central interval, while the reserved squares
lie inside it at distinct heights. For a reserved square the red
separation persists, since the cuts and strip switches use \(T,V\)
and other reserved squares avoid its two heights.

If the two target edges of a square are in distinct cycles, switch
it. Otherwise skip it, leaving any preliminary switch in place.
The observation at the start of the proof shows that no finite cycle
is created in the other colour. All the target vertices in either
cycle now lie on a common cycle and stay together through every
later merger.

Immediately after the cuts, each row segment in a strip was connected.
The strip squares therefore put all segments on a given side of a
grid in one cycle. The intact top row connects the two sides.
Likewise, each row at a reserved height \(y_e\) was intact between
its cuts, so the two target edges of \(Q_e\) were connected to the
strips of their respective grids. Processing \(Q_e\) puts these strips
in a common cycle. Connectedness of \(\mathcal D\) now puts every
strip in one cycle. In the single-grid case the strip argument alone
suffices. Since every cycle met a strip just after the cuts, this
cycle contains all of \(U\).

\subsection{Reopening the cycle}
In one selected grid use the unused pair for \(y=2h-1\) in the
positive strip. Switch the \(T,A\)-square on rows \(2h-1,2h\) in that
pair. Its target edges lie on the cycle and on the intact exterior
row \(2h\), respectively. Thus the new target double ray contains
\(U\). The auxiliary lines were again distinct and untouched.
All switches avoided \(W\), only finitely many edges changed and all
colours are free of finite cycles. This proves Lemma~\ref{lem:cover}.
\hfill\(\square\)

\section{Limits and nonisomorphic decompositions}\label{sec:limit}

Put \(X=K\cp H\). To \emph{protect} a finite vertex set is to require all subsequent
switches to avoid it. We may enlarge the set at any finite stage.

Fix a root \(o\) of \(X\) and write \(B_r\) for the ball of radius
\(r\) about \(o\) in the ambient graph. These balls are finite and
exhaust \(X\), since \(X\) is locally finite and connected.

\begin{lemma}\label{lem:retain}
Given an admissible colouring, a finite protected set and \(r\ge0\),
one can perform finitely many switches outside that set and enlarge it
to a finite protected set so that the resulting colouring is admissible
and the following holds for some \(N\). In every colouring agreeing
with it on the edges incident with the enlarged set, every pair of
vertices of \(B_r\) is joined in each colour by a walk of length at
most \(N\).
\end{lemma}
\begin{proof}
Visit the colours once each. For colour \(i\) apply
Lemma~\ref{lem:cover} with \(W\) the union of \(B_r\) and the currently
protected set. All pairs in \(B_r\) can now be joined in colour \(i\).
There are finitely many pairs, so their walks have a common length
bound \(N_i\). Every such walk lies in \(B_{r+N_i}\), by the triangle
inequality in \(X\). Add that entire ball to the protected set before
moving to the next colour. The earlier walks persist. Finally take
\(N=\max_i N_i\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:criterion}]
Starting at \(c_0\), apply Lemma~\ref{lem:retain} successively to
\(B_0,B_1,\ldots\), keeping all previously protected vertices.
We allow further finite enlargements and applications of the lemma
between stages.

Every edge has a unique eventual colour, since all incident edges of
a vertex stabilise together when it is protected. The limiting colour
classes therefore form an edge partition into spanning \(2\)-factors.
Any two vertices lie in some \(B_m\) and the retained walks join them
in each colour. Every limiting colour class is thus connected, and an
infinite connected \(2\)-regular graph is a double ray.

\step{Distinguishing rooted decompositions}
For a Hamilton decomposition \(\mathcal H\) of \(X\), define
\begin{equation}\label{eq:profile}
 d_{\mathcal H,o}(r)=
 \max\bigl\{\dist_Q(v,w):Q\in\mathcal H,\ v,w\in B_r\bigr\},
\end{equation}
where distance is measured along \(Q\). This is finite and invariant
under rooted isomorphisms, including permutations of the parts.
The inequality \(d_{\mathcal H,o}(r)\le N\) is equivalent to the
bounded-walk condition of Lemma~\ref{lem:retain}.

After the step for \(B_m\), let \(c\) be the current admissible colouring.
Some two vertices \(v,w\) lie in distinct components of colour \(V\)
in \(c\). Indeed, infinitely many standard \(V\)-lines avoid \(S(c)\)
and remain entire components. Choose \(r\ge m\) with \(v,w\in B_r\).
There are two possible continuations.
\begin{enumerate}
\item Apply Lemma~\ref{lem:retain} to \(B_r\). Let \(N\) be the bound
it supplies. Every limit along this continuation satisfies
\(d_{\mathcal H,o}(r)\le N\).
\item Keep \(c\) and protect the whole ball \(B_{r+N}\), using the
number \(N\) from the first continuation. Every path of length at
most \(N\) starting at \(v\in B_r\) stays in this ball. No such path of
colour \(V\) can reach \(w\), since there is none in \(c\).
Every limit along this continuation satisfies \(d_{\mathcal H,o}(r)>N\).
\end{enumerate}
Repeat this branching after the next ball on both sides. Every infinite
binary sequence gives a Hamilton decomposition by the same protection
argument. Two sequences first differing at a given node give distinct
values of~\eqref{eq:profile} at the radius chosen there. This yields
\(\cont\) rooted isomorphism classes.

For each unrooted class choose a representative. For each binary
sequence choose an isomorphism from its decomposition to that
representative and record the class and the image of \(o\). This
map is injective, since two equal records would give a rooted
isomorphism by composition. If there are \(\kappa\) unrooted classes,
then \(\cont\le\kappa\cdot\aleph_0\), whence \(\kappa\ge\cont\).
The countable edge set and finite palette give the reverse inequality.
\end{proof}

\begin{remark}\label{rem:local}
The proof may start at any admissible colouring \(c\) with any finite
set \(W\) already protected. Thus \(\cont\) pairwise nonisomorphic
decompositions can be coloured to agree with \(c\) on every edge
incident with \(W\).
\end{remark}

\section{Consequences}\label{sec:consequences}

\subsection{Integer lattices and finite-order generators}
Write \(L_d=P^{\cp d}\) for the standard lattice on \(\Z^d\).
It has a decomposition into \(d\) spanning double rays by
\cite[Theorem~1.2]{ELP}, or by induction using Proposition~\ref{prop:criterion}
with all horizontal colours connected.

\begin{corollary}\label{cor:grid}
If \(F\) decomposes into \(s\) Hamilton cycles and \(d\ge2\), then
\(F\cp L_d\) has \(\cont\) pairwise nonisomorphic decompositions into
\(s+d\) spanning double rays.
\end{corollary}
\begin{proof}
In Theorem~\ref{th:main} take \(G=P\) and \(H=L_{d-1}\).
\end{proof}

For instance, let \(A\) be a finite abelian group and let
\(S\subseteq A\setminus\{0\}\). Use the simple undirected Cayley
graph \(F\) with edges \(\{a,a+t\}\) for \(a\in A\), \(t\in S\).
Including both signs of a step has no effect on this edge set.
If \(F\) has a Hamilton decomposition, the steps
\[
      (S\times\{0\})\ \cup\ \{(0,e_i):1\le i\le d\}
                   \quad\text{on } A\oplus\Z^d
\]
give \(F\cp L_d\), where \(e_1,\ldots,e_d\) are the coordinate vectors.
For \(d\ge2\) this gives a case of \cite[\S6, Problem~1]{ELP} with
finite-order generators.

Indeed, the product is one-ended. Enclose the projection of a finite
vertex deletion in a box \([-n,n]^d\). From a point outside the box,
hold one coordinate outside while moving a second to \(n+1\).
Holding the second fixed, move all the others to \(n+1\), and change
the finite coordinate as needed. This joins all vertices outside the
box to a common vertex without meeting the deletion. Only finitely
many vertices remain inside. The application requires the displayed
product form of the steps and a Hamilton decomposition of \(F\).

\subsection{Several finite factors}
If finite graphs \(F_1,\ldots,F_a\) decompose into \(s_1,\ldots,s_a\)
Hamilton cycles, the finite product theorem \cite[Theorem~1.1]{Rutz}
gives a decomposition of \(F_1\cp\cdots\cp F_a\) into \(\sum_i s_i\)
Hamilton cycles. Thus Theorem~\ref{th:main} applies with this whole
product as \(F\). Only this consequence uses the finite product theorem
itself.

\begin{example}\label{ex:stong}
On the vertex set \(\{0,\ldots,10\}\), let \(J\) be the complement
of the disjoint cycles \((0,1,2)\) and \((3,4,5,6,7,8,9,10)\). The rows below, read cyclically,
give four edge-disjoint Hamilton cycles in \(J\). Their \(44\) edges
exhaust \(E(J)\).
\[
\begin{array}{rrrrrrrrrrr}
0&6&9&4&2&3&8&10&1&5&7\\
0&3&7&9&1&6&4&10&5&2&8\\
0&9&5&8&4&7&1&3&6&2&10\\
0&5&3&9&2&7&10&6&8&1&4
\end{array}
\]
For every odd \(m\ge3\), the finite product theorem gives five
Hamilton cycles in \(C_m\cp J\). Hence \(C_m\cp J\cp L\) has
\(\cont\) nonisomorphic decompositions into seven spanning double rays.

To see where the finite input is used, write \(r\le s\) for the
numbers of cycles in two finite factors and \(m,n\) for their respective
orders. Stong's four sufficient conditions \cite[Theorem~14]{Stong} are
\[
  s\le3r,\qquad r\ge3,\qquad m\text{ even},\qquad
  n\ge6\lceil s/r\rceil-3.
\]
Here \(r=1,\ s=4\), \(m\) is odd and \(n=11<21\).
The same parameters occur in every factorization of \(C_m\cp J\)
into two graphs each decomposable into a positive number of Hamilton
cycles. Indeed, at each vertex the eight neighbours in its \(J\)-layer
induce a graph of minimum degree at least five. Any two of these
eight vertices therefore have a common neighbour among the eight.
Neighbours in different Cartesian directions are never adjacent.
All eight neighbours must therefore lie in one direction. The factor
degrees are positive and even and sum to ten, so they must be eight
and two. The edges in the degree-eight direction are exactly the edges
of the \(J\)-layers, whose components have order eleven. This forces
the factor orders to be \(11\) and \(m\) as claimed.
\end{example}

\appendix
\section{Proof of the ordered selection lemma}\label{sec:appendix}

We include the argument of \cite[Appendix~A]{Rutz} in the notation
of Section~\ref{sec:finite}. The method uses independent sets of cells
and is based on the matching complex argument of Aharoni, Berger,
Kotlar and Ziv \cite{ABKZ}.

For a finite graph \(D\), write \(C_j(D)\) for the vector space over
\(\Ftwo\) with basis the independent sets of size \(j\). In particular,
\(C_0(D)\) has the single basis vector \(\varnothing\).
Define \(\partial\) by summing the sets obtained by one deletion,
with \(\partial\varnothing=0\). Since each double deletion occurs
twice, \(\partial^2=0\). Say that \(D\) has property \(\mathcal P_h\)
if, for \(0\le j<h\), every \(z\in C_j(D)\) with \(\partial z=0\)
can be written as \(\partial c\) for some \(c\in C_{j+1}(D)\).

Every graph has \(\mathcal P_0\). If a vertex is isolated, adjoining
it to sets that omit it and sending all other sets to zero defines a
linear map \(T\) with \(\partial T+T\partial=1\). This gives
\(\mathcal P_h\) for every \(h\).

\begin{lemma}\label{lem:del}
Let \(xy\) be an edge of \(D\), let \(D'=D-xy\), and obtain \(D''\)
by deleting both endpoints and all their neighbours from \(D\).
For \(h\ge1\), if \(D'\) has \(\mathcal P_h\) and \(D''\) has
\(\mathcal P_{h-1}\), then \(D\) has \(\mathcal P_h\).
\end{lemma}
\begin{proof}
Given \(z\) as above, choose \(c\) in \(D'\) with \(\partial c=z\).
A term of \(c\) fails to be independent in \(D\) precisely if it
contains \(x\) and \(y\). If such terms occur then \(j\ge1\), and
their sum is \(\{x,y\}*a\), where \(*\) denotes adjoining the indicated
vertices and \(a\in C_{j-1}(D'')\). The terms of \(\partial c\)
still containing both vertices sum to \(\{x,y\}*\partial a\). Since
\(z\) has none, \(\partial a=0\), also for \(j=1\) by convention.
Write \(a=\partial b\) in \(D''\), using \(j-1<h-1\).
Then \(c+\partial(\{x,y\}*b)\) has boundary \(z\) and all its terms
are independent in \(D\).
\end{proof}

\begin{lemma}\label{lem:array}
Let the vertices of a graph \(D\) be occupied cells of a finite array,
with edges allowed only within a row or a column. If rows
\(i=1,\ldots,h\) have at least \(2h-i\) occupied cells each, then
\(D\) has \(\mathcal P_h\). Additional rows are allowed.
\end{lemma}
\begin{proof}
Induct on \(h\). There is nothing to show for \(h=0\).
Use Lemma~\ref{lem:del} on edges within row \(h\), one at a time.
In the branch deleting endpoints and their neighbours, an earlier
row loses at most two cells, in the two affected columns. Row \(i<h\)
retains at least \(2(h-1)-i\) cells, so induction applies. Follow the
edge-deletion branch until row \(h\) is independent.

At this point it contains at least \(h\) cells. Choose one and apply
Lemma~\ref{lem:del} to its incident edges until it becomes isolated or
a deletion of endpoints and neighbours occurs. Such a deletion costs
just that cell of row \(h\). Indeed, its neighbour is in the same column
in a different row, and cannot be adjacent to another cell of row \(h\).
Each such deletion reduces the required index by one. Continue with
a surviving cell. Every branch reaches an isolated vertex or index
zero, since each application removes at least one edge.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:select}]
Suppose \(k>0\). Use tails \(x_1,\ldots,x_k\) as rows and \(V(F)\)
as columns. For \(i>0\) put colour \(i\) in cell \((x_j,z)\) if
\(x_jz\in E(C_i)\) and \(z\) is allowed by the lemma. Each cell has
at most one colour. Join distinct occupied cells in the same row or
column.

For a nonempty set \(I\) of \(h\) colours, let \(D_I\) be the induced
graph on their cells. Of the \(2h\) neighbours of \(x_j\) on the
chosen cycles, at most \(j\) are lost. The forbidden vertices other
than \(x_j\) are \(x_1,\ldots,x_{j-1},u,t_1\), and one of these is
adjacent to \(x_j\) on \(C_0\), namely \(u\) if \(j=1\) and \(x_{j-1}\)
otherwise. The first \(h\) rows therefore give \(\mathcal P_h\) for
\(D_I\) by Lemma~\ref{lem:array}.

Start with \(c_\varnothing=\varnothing\), the empty-set basis vector.
In increasing order of \(|I|\), choose \(c_I\in C_{|I|}(D_I)\) with
\[
             \partial c_I=\sum_{i\in I}c_{I\setminus\{i\}}.
\]
We regard chains for subsets of \(I\) as chains in \(D_I\). The right
side has zero boundary by double cancellation, so the required chain
exists by \(\mathcal P_{|I|}\). Map each basis set to
its set of colours if these are distinct and to zero otherwise, in
the chains of the edgeless graph on the colours. This linear map
commutes with \(\partial\). In the repeated-colour case the only
possible nonzero contributions come from deleting either member of
a unique repeated pair, and they cancel.

Inductively \(c_I\) maps to the basis vector \(I\). This holds for
the empty set, and for \(I\ne\varnothing\) the image has the nonzero
boundary \(\sum_{i\in I}(I\setminus\{i\})\), with \(I\) the only
possible basis set in that degree. For the full set of colours some
term uses every colour once. Its \(k\) independent cells use every
row and have distinct columns, as required.
\end{proof}

\newpage
\section{The Lean formalisation}\label{sec:lean}

The formal proof uses Lean~4.8.0 and mathlib v4.8.0.
A colour class is a symmetric adjacency relation.
The predicate \texttt{Grid.Partition} requires two distinct neighbours
of each colour at every vertex and a unique colour for every edge.
A double ray is specified by a bijection from \(\Z\) under which
adjacency is exactly the relation of differing by one.
The main statements are also given for mathlib's \texttt{SimpleGraph}
and its Cartesian product, with the finite decomposition specified by
Hamilton tours as in~\cite{Rutz}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\hline
Statement & Declaration in the namespace \texttt{Grid}\\
\hline
Theorem~\ref{th:grid} & \texttt{infinite\_grid}, \texttt{square\_grid}\\
Theorem~\ref{th:main} & \texttt{infinite\_product}, \texttt{mixed\_product}\\
Proposition~\ref{prop:criterion} & \texttt{World.product\_criterion}\\
Lemmas~\ref{lem:select} and~\ref{lem:colouring} & \texttt{selection}, \texttt{Cuts.criterion}\\
Lemma~\ref{lem:cover} & \texttt{Plane.cover}, \texttt{Red.cover}\\
Lemma~\ref{lem:retain} & \texttt{retain}\\
Limit and multiplicity & \texttt{limHamilton}, \texttt{limRooted}, \texttt{continuum\_of\_cover}\\
Remark~\ref{rem:local} & \texttt{protected\_product}\\
Corollary~\ref{cor:grid} & \texttt{lattice\_product}\\
Example~\ref{ex:stong} & \texttt{Example.seven}, \texttt{Example.rigidity}\\
\hline
\end{tabular}
\end{center}
\smallskip

In Section~\ref{sec:limit} a walk of length at most \(N\) is represented
by \(N\) steps in which waiting is allowed. The binary construction
distinguishes the truth values of the corresponding bounds.
The quotient in \texttt{Grid.Continuum} permits both a vertex
automorphism and a permutation of the colours. The quotient omits the root used
in the counting argument.

The file \texttt{Audit.lean} prints the definitions and the axiom
dependencies of the principal results. The only dependencies reported
are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The source archive includes the dependency manifest, the verification
script and its output.

\section*{Acknowledgements}
The author used OpenAI Codex to help develop the switching and counting
arguments, draft and revise the manuscript, write the programs for
finite tests and formalise the proof in Lean~4.

\end{document}